\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage{microtype,xcolor,enumitem,needspace,hyperref}
\hypersetup{hypertexnames=false,colorlinks=true,linkcolor=blue!45!black,
 citecolor=blue!45!black,urlcolor=blue!45!black,
 pdftitle={Chern-Pure Hyperk\"ahler Manifolds and Tight Spherical Designs},
 pdfauthor={Gerald H\"ohn}}
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\SH}{\operatorname{SH}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\td}{\operatorname{td}}
\newcommand{\RRX}{\operatorname{RR}_X}
\newcommand{\pure}{\textup{(P)}}
\title{Chern-Pure Hyperk\"ahler Manifolds\\and Tight Spherical Designs}
\author{Gerald H\"ohn\\[0.3em]
\small Department of Mathematics, Kansas State University\\
\small \href{mailto:gerald@monstrous-moonshine.de}{\texttt{gerald@monstrous-moonshine.de}}}
\date{22 November 2026}
\begin{document}
\maketitle\thispagestyle{empty}
\begin{abstract}
Let $X$ be an irreducible compact hyperk\"ahler manifold of complex
dimension $2n$, with $b=b_2(X)$. Assume that every Chern class belongs
to the subalgebra of $H^*(X,\mathbb Q)$ generated by $H^2(X,\mathbb Q)$.
We prove that $(n,b)$ is one of nine pairs; in particular,
$n\in\{1,\,2,\,3,\,5\}$ and $b\le24$. Under this assumption, the
Riemann--Roch polynomial is a scalar multiple of the Gegenbauer
polynomial $C_n^{b/2}$ after an affine change of variable. The same
polynomial determines the inner products between distinct,
non-antipodal points of a tight spherical $(2n+1)$-design in
$\mathbb R^b$. Six of the nine pairs admit such a design, unique up
to orthogonal transformation: the cross-polytope in $\mathbb R^{22}$
and the designs of $56$, $552$, $240$, $4600$, and $196560$ points
arising from $E_8$ and the Leech lattice. These are exactly the pairs
realized by known Chern-pure hyperk\"ahler manifolds, and exactly
those for which the Riemann--Roch polynomial splits over $\mathbb Q$.
\end{abstract}

\section{Introduction}

Let $X$ be an irreducible compact hyperk\"ahler manifold, and write
\[
 \dim_{\mathbb C}X=2n,\qquad b=b_2(X).
\]
For the general theory, including deformations and period maps, we
refer to Huybrechts \cite{Huybrechts99}.

We call $X$ \emph{Chern-pure} when every Chern class belongs to the
rational subalgebra of cohomology generated by $H^2(X,\mathbb Q)$.
This is condition (P) below. Under this condition, the Riemann--Roch
polynomial is a scalar multiple of the Gegenbauer polynomial
$C_n^{b/2}$ after an affine change of variable. The same polynomial
occurs in the theory of tight spherical $(2n+1)$-designs in
$\mathbb R^b$. We determine the possible pairs $(n,b)$, identify the
tight designs for these pairs, and compare the lattices of the known
examples.

Our main result, Theorem~\ref{thm:purity-classification}, restricts
$(n,b)$ to the following nine pairs:
\[
 \begin{array}{c|cccc}
 n&1&2&3&5\\ \hline
 b&22&5,\,7,\,8,\,23&5,\,8,\,23&24.
 \end{array}
\]
In particular, the complex dimension is at most ten.

The numerical lists in complex dimensions four and six are already
known. Assuming that $c_2$ belongs to the subalgebra generated by
$H^2$, Guan \cite{Guan}, Main Theorem, part~(5), obtained the
fourfold list, and Fu--Wang--Wang--Zheng \cite{FWWZ}, Theorem~1.3,
obtained the sixfold list. By Lemma~\ref{p:middle-Todd}, this
assumption is equivalent to (P) in these dimensions. Our proof
recovers these cases within a uniform characteristic-class calculation
and settles the higher-dimensional possibilities under (P):
it excludes $n=4$ and $n\ge6$, leaving only $(n,b)=(5,24)$
for $n\ge4$.

Table~\ref{tab:intro-pairs} displays the known realizations, the roots
of the common Gegenbauer polynomial, and the corresponding designs.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}c l c p{0.40\textwidth}@{}}
\toprule
$(n,b)$&Known realization&Zeros of $C_n^{b/2}$&Tight $(2n+1)$-design\\
\midrule
$(1,22)$&K3 surface&$0$&$44$ vertices of the cross-polytope\\
$(2,5)$&open&$\pm1/\sqrt7$&none\\
$(2,7)$&$\mathrm{Kum}_2$&$\pm1/3$&$56$ minimal vectors of $E_7^*$\\
$(2,8)$&open&$\pm1/\sqrt{10}$&none\\
$(2,23)$&$\mathrm{K3}^{[2]}$&$\pm1/5$&$552$ vectors on the $276$ equiangular lines\\
$(3,5)$&open&$0$, $\pm1/\sqrt3$&none\\
$(3,8)$&$\mathrm{OG}_6$&$0$, $\pm1/2$&$240$ roots of $E_8$\\
$(3,23)$&$\mathrm{K3}^{[3]}$&$0$, $\pm1/3$&$4600$ minimal vectors of the shorter Leech lattice\\
$(5,24)$&$\mathrm{OG}_{10}$&$0$, $\pm1/4$, $\pm1/2$&$196560$ minimal vectors of the Leech lattice\\
\bottomrule
\end{tabular}
\caption{The nine possible parameter pairs under (P). ``Open'' means
that no Chern-pure hyperk\"ahler manifold with these parameters is known.
The three design nonexistence statements are proved in
Corollary~\ref{cor:design-three-exclusions}.}
\label{tab:intro-pairs}
\end{table}

The proof uses the square-root Todd identity, the Fujiki relations,
and characteristic-class integrality. A valuation argument bounds $n$
independently of $b$, and divisibility conditions leave finitely many
pairs $(n,b)$ to check by computer. The program is included in the
appendix. A Bernoulli-prime obstruction then excludes all remaining
cases with $n\ge6$. The remaining low-dimensional cases follow from
index identities and, in complex dimension four, Salamon's relation
among Betti numbers \cite{Salamon95,Salamon96}.

Tight spherical designs of strength at least four are rare. In the
range $4\le d\le24$, the classical restrictions leave exactly five
parameter pairs for tight designs of odd strength at least five, and all five
occur in the Chern-purity list under $d=b$ and $t=2n+1$.
Section~\ref{sec:design-classification} begins with these restrictions.
Theorem~\ref{thm:design-admissible} gives the comparison:
the five exceptional designs and the cross-polytope at $(n,b)=(1,22)$
account for six of the nine pairs, with a unique configuration in each
case. The other three are excluded by quadratic conjugacy of the
eigenvalues of an integral Gram matrix. We construct the six designs
from classical lattice models, prove the two root-system
characterizations, and describe the classical uniqueness results
for the other three higher-strength cases.

The common polynomial is the normalized Gegenbauer kernel
$C_n^{b/2}(t)/C_n^{b/2}(1)$. On the hyperk\"ahler side it is a centered
and normalized Riemann--Roch polynomial. On the sphere,
$C_n^{b/2}(t)$ itself is the reproducing kernel of homogeneous
degree-$n$ polynomial functions with respect to the normalized surface
measure; dividing by
$C_n^{b/2}(1)$ normalizes its diagonal to one. The extended Mukai
space explains the parameter $b/2$ and the affine change of variable.
Section~\ref{sec:comparison} compares the Beauville--Bogomolov lattices
of the known manifolds with the integer spans of the designs. It also
relates the discriminant forms of the even sublattice of the shorter
Leech lattice and the Beauville--Bogomolov lattice of $\mathrm{K3}^{[3]}$.

The roots give a further consequence. Under (P), the Riemann--Roch
polynomial has distinct negative real roots in arithmetic progression,
confirming \cite{BS}, Conjecture~5.1(1), in this case. It splits over
$\mathbb Q$ precisely for the six parameter pairs with designs in
Table~\ref{tab:intro-pairs}.

\section{The possible parameters under Chern purity}
\label{sec:purity-classification}

Let $X$ be an irreducible compact hyperk\"ahler manifold, and put
\[
 \dim_{\mathbb C}X=2n,\qquad b=b_2(X)\ge3,\qquad
 \operatorname{SH}(X,\mathbb Q)=\langle H^2(X,\mathbb Q)\rangle.
\]
We call $X$ \emph{Chern-pure} if
\begin{equation}\tag{P}\label{p:purity}
 c_{2j}(X)\in\operatorname{SH}(X,\mathbb Q)
 \qquad(1\le j\le n).
\end{equation}
The odd Chern classes vanish. Condition \eqref{p:purity} concerns
characteristic classes; it does not require all cohomology to be generated
by $H^2$.

\begin{theorem}[Possible parameters]\label{thm:purity-classification}
If $X$ is Chern-pure, its parameters belong to the following list:
\[
 \begin{array}{c|cccc}
 n&1&2&3&5\\ \hline
 b_2(X)&22&5,\,7,\,8,\,23&5,\,8,\,23&24.
 \end{array}
\]
In particular, $\dim_{\mathbb C}X\le10$ and $b_2(X)\le24$.
\end{theorem}

\subsection{The characteristic-class formula}

Write $q(h)=B(h,h)$ for a positive rational normalization of the
Beauville--Bogomolov form, of signature $(3,b-3)$. Let $C>0$ be defined by
\[
 \int_X h^{2n}=Cq(h)^n.
\]
If $G$ is the Gram matrix of $B$ in a basis $x_1$, $\ldots$, $x_b$ of
$H^2(X,\mathbb Q)$, set
\[
 Q=q^\vee=\sum_{i,j}(G^{-1})_{ij}x_ix_j\in H^4(X,\mathbb Q).
\]
For a deformation-invariant characteristic class $\alpha\in H^{4j}$,
write $C(\alpha)$ for its generalized Fujiki constant:
\[
 \int_X\alpha h^{2n-2j}=C(\alpha)q(h)^{n-j}.
\]
Define the positive constant
\begin{equation}\label{p:r}
 r=\frac{(2n-1)C(c_2)}{24C}.
\end{equation}
We use the Fujiki identities and Nieper's square-root Todd identity
\cite{Nieper}. In the present normalization, the latter is
\begin{equation}\label{p:nieper}
 \int_X\sqrt{\operatorname{td}_X}\,e^h
 =\left(1+\frac{q(h)}{2r}\right)^n
   \int_X\sqrt{\operatorname{td}_X}.
\end{equation}
For this normalization and the contraction formula below, see also
\cite{BS}, Proposition~2.4 and Theorem~2.5.

We use $(a)_j=a(a+1)\cdots(a+j-1)$ for a rising factorial and
$a^{\underline j}=a(a-1)\cdots(a-j+1)$ for a falling factorial.
The Gegenbauer polynomials are normalized by
\[
 C_n^\lambda(1)=\frac{(2\lambda)_n}{n!}.
\]

\begin{proposition}\label{p:characteristic-formula}
Assume \eqref{p:purity}, and put
\[
 a=\frac b2+n-1,\qquad u=\frac r2Q,\qquad
 S(U)=\sum_{j=0}^n\frac{U^j}{j!a^{\underline j}}.
\]
Then
\begin{align}
 \sqrt{\operatorname{td}_X}&=S(u),\label{p:S}\\
 c_2&=\frac{24r}{b+2n-2}Q=\frac{24}{a}u,\label{p:c2}\\
 \operatorname{RR}_X(z)
 &=(n+1)\frac{C_n^{b/2}(1+z/(4r))}{C_n^{b/2}(1)},\label{p:RR}\\
 \int_Xu^n&=\frac{(n+1)n!(b/2)_n^2}{(b)_n}.\label{p:utop}
\end{align}
Here $\operatorname{RR}_X(q(c_1(L)))=\chi(X,L)$ for every line
bundle $L$. Every Chern number is determined by $(n,b)$.
\end{proposition}

\begin{proof}
Characteristic classes remain Hodge classes on every small deformation.
Within $\SH^{4j}(X,\mathbb Q)$, the classes that remain of type
$(2j,2j)$ on all small deformations form the line generated by $Q^j$;
see \cite{Beckmann}, Lemma~3.2. Thus
\eqref{p:purity} makes every component of $\sqrt{\operatorname{td}_X}$
a multiple of a power of $Q$.

Polarizing the Fujiki identity and contracting with the inverse form
gives
\begin{equation}\label{p:contraction}
 C(Q^j)=C\prod_{i=1}^j\frac{b+2n-2i}{2n+1-2i}.
\end{equation}
Comparison of the coefficients of $q(h)^{n-j}$ in
\eqref{p:nieper}, with \eqref{p:contraction}, gives
\eqref{p:S}. Its degree-four component is $c_2/24$, proving
\eqref{p:c2}.

For $t_j=[U^j]S(U)^2$, Vandermonde convolution gives
\begin{equation}\label{p:tj}
 t_j=\frac{(b+2n-2j)_j}{j!(b/2+n-j)_j^2},\qquad
 t_n=\frac{(b)_n}{n!(b/2)_n^2}.
\end{equation}
Since $\int_X\operatorname{td}_X=\chi(X,\mathcal O_X)=n+1$,
we have $\int_Xu^n=(n+1)/t_n$, proving \eqref{p:utop}.
Substitution in Hirzebruch--Riemann--Roch yields
\[
 \operatorname{RR}_X(z)=
 \frac{(n+1)n!}{(b)_n}
 \sum_{k=0}^n\frac{(b/2)_k(b+2k)_{n-k}}{k!(n-k)!}
                      \left(\frac{z}{2r}\right)^k.
\]
The Taylor formula
\[
 \frac{d^k}{dt^k}C_n^\lambda(t)
 =2^k(\lambda)_k C_{n-k}^{\lambda+k}(t)
\]
identifies this expression with \eqref{p:RR}.

Let $x_1$, $-x_1$, $\ldots$, $x_n$, $-x_n$ be the formal
Chern roots and put $p_j=\sum_i x_i^{2j}$. The characteristic
power series gives
\begin{equation}\label{p:logTodd}
 \log\sqrt{\operatorname{td}_X}
 =-\sum_{j=1}^n\frac{B_{2j}}{2j(2j)!}p_j,
\end{equation}
where $B_{2j}$ denotes a Bernoulli number. Every coefficient is nonzero.
Thus \eqref{p:S} determines all the $p_j$, and Newton's identities
determine $c_{2j}=\gamma_j(n,b)u^j$. Equation~\eqref{p:utop} then
determines every top Chern monomial without dependence on $r$.
\end{proof}

\paragraph{Why the Gegenbauer parameter is $b/2$.}
The extended Mukai space explains both the Gegenbauer parameter and
the affine shift in \eqref{p:RR}. Let
\[
 E=\mathbb Q\alpha\oplus H^2(X,\mathbb Q)\oplus\mathbb Q\beta,
 \qquad (\alpha,\alpha)=(\beta,\beta)=0,\quad(\alpha,\beta)=-1,
\]
with $H^2$ orthogonal to $\alpha$ and $\beta$ and carrying $B$.
The extended Mukai space $E$ has dimension $b+2$. The Verbitsky
component identifies with the harmonic tensors
$\ker(\Delta:\Sym^nE\to\Sym^{n-2}E)$; let $\pi$ be harmonic
projection, with the target of $\Delta$ understood as zero when
$n=1$. For $h\in H^2(X,\mathbb Q)$, put
\[
 v_0=\alpha+r\beta,\qquad
 v_h=\alpha+h+\bigl(r+q(h)/2\bigr)\beta.
\]
Then
\begin{equation}\label{p:Mukai-shift}
 (v_0,v_0)=(v_h,v_h)=-2r,\qquad
 \frac{(v_0,v_h)}{(v_0,v_0)}=1+\frac{q(h)}{4r}.
\end{equation}
By \cite{Beckmann}, Section~2.2, Proposition~3.4 and equation~(4.3),
the projections of the Mukai vectors
$\sqrt{\td_X}$ and $e^h\sqrt{\td_X}$ correspond to
$\pi(v_0^n/n!)$ and $\pi(v_h^n/n!)$. The cited line-bundle
formula extends to every $h$: cup product with $h$ acts on $E$ by
$\alpha\mapsto h$, $x\mapsto B(h,x)\beta$ for $x\in H^2$,
and $\beta\mapsto0$; its exponential sends $v_0$ to $v_h$.
Under (P) both Mukai vectors already belong to $\SH$. For the
induced invariant tensor pairing, the harmonic addition identity gives
\[
 \frac{\langle\pi(v_0^n),\pi(v_h^n)\rangle}
      {\langle\pi(v_0^n),\pi(v_0^n)\rangle}
 =\frac{C_n^{b/2}\bigl((v_0,v_h)/(v_0,v_0)\bigr)}{C_n^{b/2}(1)}.
\]
The left side is $\RRX(q(h))/(n+1)$: the cohomological Mukai
pairing with $\sqrt{\td_X}$ is $\int_Xe^h\td_X$, and its
self-pairing is $\chi(X,\mathcal O_X)=n+1$. The parameter is
$(\dim E-2)/2=b/2$. The addition identity is algebraic and therefore
holds for the indefinite form on $E$.

\begin{lemma}[A single-component criterion]\label{p:middle-Todd}
Index the square-root Todd components by cohomological degree:
\[
 T_j=(\sqrt{\td_X})_{4j},\qquad m=\lfloor n/2\rfloor.
\]
Then condition \pure\ is equivalent to
$T_m\in\SH^{4m}(X,\mathbb Q)$.
\end{lemma}
\begin{proof}
For a K\"ahler class $\omega$, write $L_\omega$ and
$\Lambda_\omega$ for its Lefschetz operators. Jiang's identity
(\cite{Jiang}, Corollary~3.20) is
\[
 \Lambda_\omega T_j=\lambda(\omega)^{-1}L_\omega T_{j-1},
 \qquad\lambda(\omega)>0.
\]
The algebra $\SH(X,\mathbb R)$ is a submodule for the semisimple
Looijenga--Lunts--Verbitsky Lie algebra. Choose an invariant complement
and write $\varepsilon_j$ for the component of $T_j$ in it.
Projection commutes with the Lefschetz operators, so the same identity
holds for the $\varepsilon_j$.

Suppose $\varepsilon_m=0$. For $j=m$, $m-1$, $\ldots$, $1$,
$L_\omega$ is injective on $H^{4j-4}(X,\mathbb R)$ because
$4j-4<2n$. Descending induction gives $\varepsilon_{j-1}=0$.
For $j=m+1$, $\ldots$, $n$, $\Lambda_\omega$ is injective on
$H^{4j}(X,\mathbb R)$ because $4j>2n$. Ascending induction
gives $\varepsilon_j=0$. Thus all $T_j$ belong to $\SH$.
Taking the logarithm, using the nonzero Bernoulli coefficients in
\eqref{p:logTodd}, and applying Newton's identities recovers every
Chern class in $\SH$. Since
$\SH(X,\mathbb R)\cap H^*(X,\mathbb Q)=\SH(X,\mathbb Q)$,
the conclusion also holds over $\mathbb Q$. The converse follows
because the Todd components are
polynomials in the Chern classes.
\end{proof}

Explicitly,
\[
 T_1=\frac{c_2}{24},\qquad
 T_2=\frac{7c_2^2-4c_4}{5760}.
\]
Thus $c_2\in\SH^4$ suffices in complex dimensions four and six;
in dimensions eight and ten the single test is
$7c_2^2-4c_4\in\SH^8$. The middle-component criterion is also
noted in \cite{Jiang}, Remark~3.21(2). The descent in our proof
requires injectivity of $L_\omega$ on $H^{4j-4}(X,\mathbb R)$,
which the hard Lefschetz theorem guarantees when $4j-4<2n$. The unrestricted
descent asserted in \cite{BS}, Proposition~2.8, requires a further
argument outside this range. We use the middle-component criterion
proved above.

For later use, write $\ell_j=[U^j]\log S(U)$. Equations
\eqref{p:logTodd} and \eqref{p:tj} give the tangent-bundle index
\begin{equation}\label{p:tangent-index}
 F_n(b):=\chi(X,T_X)
 =(n+1)\left(2n-\sum_{j=1}^n
     \frac{4j}{B_{2j}}\ell_j\frac{t_{n-j}}{t_n}\right).
\end{equation}
\subsection{An absolute cutoff from \texorpdfstring{$\int_Xc_2^n$}{the top power of c2}}

Set
\[
 d=b+2n-2\ge2n+1,\qquad K_n=(n+1)!12^n.
\]
From \eqref{p:c2} and \eqref{p:utop},
\begin{equation}\label{p:c2-power}
\begin{aligned}
 I_n(b):=\int_Xc_2^n
 &=\frac{K_n\prod_{j=0}^{n-1}(b+2j)^2}
          {d^n\prod_{j=0}^{n-1}(b+j)}\\
 &=\frac{K_n\prod_{k=1}^{n-1}(d-2k)^2}
          {d^{n-2}\prod_{j=0}^{n-1}(b+j)}.
\end{aligned}
\end{equation}
Consequently, for $n\ge3$, its integrality implies
\begin{equation}\label{p:divisibility}
 d^{n-2}\mid K_n\prod_{k=1}^{n-1}(d-2k)^2.
\end{equation}

\begin{lemma}\label{p:valuation}
For $n\ge3$, $d\ge2n+1$, and every prime $p$,
\[
 v_p\!\left(\prod_{k=1}^{n-1}(d-2k)\right)
 \le(n-2)v_p(2)+v_p((n-2)!)+\lfloor\log_p(d-2)\rfloor.
\]
\end{lemma}
\begin{proof}
Choose $k_0$ maximizing $v_p(d-2k_0)$. For $k\ne k_0$,
the ultrametric inequality gives
$v_p(d-2k)\le v_p(2(k-k_0))$. The product of the differences
has valuation at most
\[
 (n-2)v_p(2)+v_p((k_0-1)!(n-1-k_0)!)
 \le(n-2)v_p(2)+v_p((n-2)!).
\]
The removed factor is a positive integer at most $d-2$.
\end{proof}

\begin{proposition}\label{p:cutoff}
If $n\ge3$, $b\ge3$, and $I_n(b)$ is integral, then $n\le575$.
\end{proposition}
\begin{proof}
For $p\mid d$, reducing \eqref{p:divisibility} modulo $p$ shows
that $p$ divides $K_n2^{2n-2}((n-1)!)^2$. Hence $p\le n+1$.
Writing $e_p=v_p(d)$, Lemma~\ref{p:valuation} gives
\begin{equation}\label{p:valuation-bound}
 (n-2)e_p\le v_p(K_n)+2(n-2)v_p(2)
              +2v_p((n-2)!)+2\log_p d.
\end{equation}
Multiplication by $\log p$ and summation over $p\mid d$ yields
\[
 (n-2-2\omega(d))\log d
 \le\log\bigl((n+1)!48^n((n-2)!)^2\bigr),
\]
where $\omega(d)$ counts the distinct prime divisors of $d$.
Every prime other than $2$ and $3$ is congruent to $1$ or $5$ modulo $6$,
so $\omega(d)\le\pi(n+1)\le(n+1)/3+3$. Therefore, for $n>26$,
\[
 \log d\le
 \frac{3((3n-3)\log(n+1)+n\log48)}{n-26}.
\]
For $n\ge260$, the coefficients of $\log(n+1)$ and $\log48$
are at most $10$ and $10/3$, respectively. It follows that
\begin{equation}\label{p:polynomial-bound}
 d\le48^{10/3}(n+1)^{10}<2^{19}(n+1)^{10}.
\end{equation}
The strict inequality is equivalent to $3^{10}<2^{17}$.

Suppose now $n\ge576$, and put $L(n)=19\log2+10\log(n+1)$.
Using $v_p(m!)\le m/(p-1)$ and \eqref{p:polynomial-bound} in
\eqref{p:valuation-bound}, we obtain
\begin{align*}
 p\ge5:\quad (n-2)e_p&\le\frac{3n-3}{4}+\frac{2L(n)}{\log5},\\
 (n-2)e_2&\le7n-7+\frac{2L(n)}{\log2},\\
 (n-2)e_3&\le\frac{5n-3}{2}+\frac{2L(n)}{\log3}.
\end{align*}
At $n=576$, the inequality $577<2^{10}$ gives $L(576)<119\log2$.
The three right sides are respectively less than
\[
 \frac{1725}{4}+119<574,\qquad
 4025+238<8\cdot574,\qquad
 \frac{2877}{2}+238<3\cdot574.
\]
These inequalities persist for $n\ge576$: the derivatives of the
logarithmic terms are $20/((n+1)\log p)$, smaller than the
respective linear margins $1/4$, $1$, and $1/2$.
Thus $e_p=0$ for $p\ge5$, $e_2\le7$, and $e_3\le2$.
Hence $d\mid2^7 3^2=1152$, contradicting $d\ge2n+1\ge1153$.
\end{proof}

\subsection{The finite calculation}

\begin{lemma}\label{p:finite-sieve}
For integers $n\ge3$ and $b\ge3$, $I_n(b)$ is integral exactly
for the pairs in the following table:
\[
\begin{array}{c|l|l}
 n&b&d=b+2n-2\\ \hline
 3&5,\,8,\,23&9,\,12,\,27\\
 4&3&9\\
 5&24&32\\
 7&4&16\\
 21&8&48\\
 22&6&48\\
 23&4&48\\
 31&4&64\\
 45&8&96\\
 46&6&96\\
 47&4&96
\end{array}
\]
\end{lemma}

\begin{proof}
Proposition~\ref{p:cutoff} reduces the problem to $3\le n\le575$.
For each prime $p\le n+1$, put
\[
 h_p=v_p(2)+\lfloor\log_p(n-1)\rfloor,\qquad
 R_p=v_p(K_n)+2(n-1)v_p(2)+2v_p((n-1)!).
\]
We first bound $e_p=v_p(d)$ by
\begin{equation}\label{p:initial-exponents}
 E_p=\max\left\{h_p,\,\left\lfloor\frac{R_p}{n-2}\right\rfloor\right\}.
\end{equation}
Indeed, if $e_p>h_p$, then $v_p(d-2k)=v_p(2k)$ for every
$1\le k<n$, and \eqref{p:divisibility} supplies the second bound.
Otherwise the first bound applies. Thus $d\mid D=\prod p^{E_p}$.

Let $A_p=v_p(K_n)+2(n-2)v_p(2)+2v_p((n-2)!)$.
If $D<2n+1$, there is no admissible $d$. Otherwise Lemma~\ref{p:valuation}
and $d\le D$ permit the refinement
\begin{equation}\label{p:refined-exponents}
 E_p\longleftarrow\min\left\{E_p,\,
 \left\lfloor\frac{A_p+2\lfloor\log_p(D-2)\rfloor}{n-2}\right\rfloor
 \right\}.
\end{equation}
Recompute $D$ and repeat until the exponents stabilize or $D<2n+1$.
This process terminates, since the nonnegative exponents only decrease.
In the stable case, enumerate every divisor $d\mid D$ with $d\ge2n+1$,
set $b=d-2n+2$, and test \eqref{p:c2-power} exactly.

All bounds follow from integrality, and every remaining divisor is
tested. The program in Appendix~\ref{app:purity-sieve} gives the
displayed rows.
For $6\le n\le575$, it tests $3911$ final divisors in total; the largest
individual list has $361$ divisors, at $n=14$. The printed program
checks the survivor table and these counts with assertions.
\end{proof}

\subsection{The Bernoulli-prime obstruction}

With the formal roots used in \eqref{p:logTodd}, Newton's identities are
\[
 p_j+c_2p_{j-1}+\cdots+c_{2j-2}p_1+jc_{2j}=0.
\]
Therefore each $p_j$ is an integral polynomial in the Chern classes;
these $p_j$ are Newton polynomials, not Pontryagin classes. In particular,
\begin{equation}\label{p:newton-integrality}
 \int_Xp_6c_2^{n-6}\in\mathbb Z\qquad(n\ge6).
\end{equation}
Write
\[
 \frac{S'(U)}{S(U)}=\sum_{k=0}^{n-1}g_kU^k\pmod{U^n}.
\]
The coefficients of $S$ satisfy $aS'-US''=S\pmod{U^n}$.
Consequently,
\begin{equation}\label{p:log-derivative-recurrence}
 g_0=\frac1a,\qquad
 (a-k)g_k=\sum_{i=0}^{k-1}g_i g_{k-1-i}
 \quad(1\le k\le n-1).
\end{equation}
Since $g_5=6\ell_6$, $B_{12}=-691/2730$, and $c_2=(48/d)u$,
equation~\eqref{p:logTodd} gives
\begin{equation}\label{p:newton-six}
 p_6=-\frac{2\cdot12!}{B_{12}}g_5u^6
 =-\frac{2\cdot12!}{B_{12}}g_5
       \left(\frac d{48}\right)^6c_2^6.
\end{equation}

\begin{proposition}\label{p:no-high-n}
There is no Chern-pure irreducible compact hyperk\"ahler manifold with
$n\ge6$.
\end{proposition}
\begin{proof}
The eight pairs with $n\ge6$ in Lemma~\ref{p:finite-sieve} have
$d\in\{16,\,48,\,64,\,96\}$. The recurrence
\eqref{p:log-derivative-recurrence}, evaluated modulo $691$, gives
\[
 \begin{array}{c|rrrr}
 d&16&48&64&96\\ \hline
 g_5\bmod691&275&296&647&121.
 \end{array}
\]
All denominators in the recurrence through $g_5$ are $691$-adic
units for these values of $d$. Thus $g_5$ is a $691$-adic unit,
and the scalar multiplying $c_2^6$ in \eqref{p:newton-six} has
$691$-adic valuation $-1$.
Every factorial and linear factor in \eqref{p:c2-power} is a
$691$-adic unit: here $n+1\le48$ and $d\le96$.
Consequently $v_{691}(I_n(b))=0$, and
\[
 v_{691}\!\left(\int_Xp_6c_2^{n-6}\right)=-1.
\]
This contradicts \eqref{p:newton-integrality}.
\end{proof}

\subsection{The remaining dimensions}

\begin{proof}[Proof of Theorem~\ref{thm:purity-classification}]
Proposition~\ref{p:no-high-n} excludes $n\ge6$.
Lemma~\ref{p:finite-sieve} gives $b\in\{5,\,8,\,23\}$ for $n=3$ and
$b=24$ for $n=5$. For $n=4$, the only surviving value is $b=3$.
The tangent index \eqref{p:tangent-index} specializes to
\[
 F_4(b)=-\frac{40(5b^4-28b^3+111b^2+468b-3348)}
                    {(b+1)(b+3)(b+6)^2},
 \qquad F_4(3)=\frac{80}{3},
\]
contrary to index integrality.

For $n=2$, Proposition~\ref{p:characteristic-formula} and
$\int_X\operatorname{td}_X=3$ give
\begin{equation}\label{p:fourfold-chern}
 \int_Xc_2^2=\frac{864b}{b+1},\qquad
 e(X)=\int_Xc_4=432-\frac{2592}{b+1}.
\end{equation}
Salamon's identity is
\[
 b_4=46+10b-b_3;
\]
see \cite{Salamon95}, Theorem~1 and equation~(7).
Together with $e(X)=2+2b+b_4-2b_3$, it gives
\begin{equation}\label{p:fourfold-betti}
 b_3=\frac{4(b-23)(b-8)}{b+1},\qquad
 b_4-\binom{b+1}{2}
 =-\frac{(b-23)(b^2+13b-60)}{2(b+1)}.
\end{equation}
Both quantities are nonnegative. For the second, the cup-product map
$\operatorname{Sym}^2H^2(X,\mathbb Q)\to H^4(X,\mathbb Q)$ is
injective: polarization of the Fujiki identity induces, up to a
nonzero scalar, the form
$\operatorname{tr}(A)\operatorname{tr}(B)+2\operatorname{tr}(AB)$
on symmetric tensors identified with $q$-self-adjoint endomorphisms.
This form is nondegenerate on the scalar and traceless parts, since
$b+2\ne0$.
The inequalities in \eqref{p:fourfold-betti} exclude $b=3$ and $b>23$,
and restrict the remaining possibilities to $b\in\{4,\,5,\,6,\,7,\,8,\,23\}$.
Integrality of $\int_Xc_2^2$ is equivalent to $b+1\mid864$, which
excludes $b=4$ and $b=6$ and leaves $b\in\{5,\,7,\,8,\,23\}$.

Finally, for $n=1$, the Todd formula and $\chi(X,\mathcal O_X)=2$
give $\int_Xc_2=24$. Since $X$ is simply connected,
$e(X)=2+b_2(X)$, and hence $b=22$.
\end{proof}

\subsection{The roots of the Riemann--Roch polynomial}

\begin{corollary}\label{p:RR-roots}
For every Chern-pure irreducible compact hyperk\"ahler manifold,
the roots of $\RRX$ are distinct negative real numbers in arithmetic
progression. Moreover, $\RRX$ splits over $\mathbb Q$ if and only if
\[
 (n,b)\in\{(1,22),\,(2,7),\,(2,23),\,(3,8),\,(3,23),\,(5,24)\}.
\]
These are exactly the rows of Table~\ref{tab:intro-pairs} admitting
a tight spherical $(2n+1)$-design in dimension $b$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:purity-classification}, there are only the nine
parameter pairs in Table~\ref{tab:intro-pairs}. Their displayed
Gegenbauer roots are distinct, lie in $(-1,1)$, and form arithmetic
progressions (with the usual vacuous interpretation for a singleton).
Equation~\eqref{p:RR} sends a root $t$ to $z=4r(t-1)$.
Since $r\in\mathbb Q_{>0}$, the resulting roots are negative and
retain both the arithmetic-progression property and rationality.
The only irrational root sets occur at $(2,5)$, $(2,8)$, $(3,5)$.
The design assertions follow from the constructions in
Section~\ref{subsec:design-existence} and
Corollary~\ref{cor:design-three-exclusions}.
\end{proof}

This proves \cite{BS}, Conjecture~5.1(1), under (P). For $n\le3$,
symmetry of the Gegenbauer roots already gives an arithmetic progression;
the remaining case in the parameter list is $(n,b)=(5,24)$.
In the primitive integral Beauville--Bogomolov normalization, part~(2) of that
conjecture predicts negative even integer roots with successive
difference two, which is stronger than the rationality statement above.

\section{Tight spherical designs and the Chern-purity parameters}
\label{sec:design-classification}

Let $d\ge3$, and give $S^{d-1}$ surface measure of total mass one.
A finite nonempty subset $D\subset S^{d-1}$ is a \emph{spherical
$t$-design} if
\[
 \frac1{|D|}\sum_{x\in D}f(x)=\int_{S^{d-1}}f\,d\sigma
 \qquad(\deg f\le t).
\]
It is called \emph{tight} if it attains the corresponding Fisher bound
\[
 |D|\ge
 \begin{cases}
  \displaystyle\binom{d+e-1}{e}+\binom{d+e-2}{e-1},&t=2e,\\[6pt]
  \displaystyle2\binom{d+e-1}{e},&t=2e+1;
 \end{cases}
\]
see \cite{DGS}, Theorems~5.11 and~5.12. For odd strength, equality
forces antipodality: every tight $(2e+1)$-design satisfies $D=-D$.
We prove the odd bound and this equality statement in
Theorem~\ref{thm:design-fisher}.

Tightness imposes severe restrictions. By the Bannai--Damerell theorem,
for $d\ge3$ the only possible strengths are
\[
 t\in\{1,\,2,\,3,\,4,\,5,\,7,\,11\},
\]
and strength eleven requires $d=24$;
see \cite{BannaiDamerellI,BannaiDamerellII} and
\cite{BannaiSurvey}, Theorem~2.16. Strengths one, two, and three
give the elementary families of antipodal pairs, regular simplices,
and cross-polytopes. For odd strength at least five, the dimension
restrictions are as follows, with $a$ and $q$ integers:
\[
 \begin{array}{c|l|c}
  t&\text{Necessary dimension }d&\text{If }d\le24\\ \hline
  5&3\ \text{or}\ (2a+1)^2-2,\quad a\ge1&3,\,7,\,23\\
  7&3q^2-4,\quad q\ge2&8,\,23\\
  11&24&24.
 \end{array}
\]
See \cite{NebeVenkov}, Section~1, and \cite{BannaiSurvey},
Section~2.4. Every entry in the last column is realized.
The dimension-three case is the regular icosahedron; the other five
are the $E_8$ and Leech configurations in Table~\ref{tab:intro-pairs},
whose constructions and uniqueness are discussed below. The classification
at strengths five and seven remains open in higher dimensions, with
further arithmetic exclusions in \cite{BMV,NebeVenkov,Xu2026}.
Existence of a tight $4$-design in dimension $d$ is equivalent to
existence of a tight $5$-design in dimension $d+1$. The known
strength-four examples for $d\ge3$ have dimensions $6$ and $22$;
see \cite{BannaiSurvey}, Section~2.4.

The bound $b\le24$ in Theorem~\ref{thm:purity-classification} puts the
Chern-purity problem entirely within the dimension range of the table.
Under $d=b$ and $t=2n+1$, all five entries with $d\ge4$ in the last
column occur in the Chern-purity list. The icosahedron would give $(n,b)=(2,3)$,
which that list excludes. The additional design pair $(1,22)$ belongs
to the cross-polytope family. The following theorem compares the
nine Chern-purity pairs with the design parameters.

\begin{theorem}[Tight designs for the Chern-purity parameters]
\label{thm:design-admissible}
Let $(n,b)$ be one of the nine pairs in
Theorem~\ref{thm:purity-classification}. A tight spherical
$(2n+1)$-design in $\mathbb R^b$ exists if and only if
\[
 (n,b)\in\{(1,22),\,(2,7),\,(2,23),\,(3,8),\,(3,23),\,(5,24)\}.
\]
For each of these six pairs, the design is unique up to orthogonal
transformation. Its model and cardinality are given in
Table~\ref{tab:intro-pairs}.
\end{theorem}

We use $d$ and $e$ in the general kernel argument, and specialize
to $d=b$ and $e=n$ for the Chern-purity parameters.

\subsection{The Fisher bound and the common Gegenbauer kernel}

Let $\mathcal H_j$ be the space of spherical harmonics of degree $j$,
and put
\[
 h_j=\dim\mathcal H_j
 =\binom{d+j-1}{j}-\binom{d+j-3}{j-2},\qquad
 Q_j(t)=\frac{d+2j-2}{d-2}C_j^{(d-2)/2}(t).
\]
A binomial coefficient with negative lower index is zero. The addition
formula identifies $Q_j(\langle u,v\rangle)$ with the reproducing
kernel of $\mathcal H_j$, so $Q_j(1)=h_j$. The restrictions of
homogeneous degree-$e$ polynomials form the direct sum
$\mathcal H_e\oplus\mathcal H_{e-2}\oplus\cdots$. Its reproducing
kernel is
\begin{equation}\label{eq:design-kernel}
 K_e(t)=\sum_{j=0}^{\lfloor e/2\rfloor}Q_{e-2j}(t)
       =C_e^{d/2}(t),
 \qquad M_e:=K_e(1)=\binom{d+e-1}{e}.
\end{equation}
The identity follows by telescoping the usual Gegenbauer identities.
The parameter $d/2$ therefore comes from the sum of all harmonics
of the appropriate parity, rather than from $\mathcal H_e$ alone.
This is the same parameter that appears in the normalized
Riemann--Roch polynomial under (P).

\begin{theorem}[Odd Fisher bound and its equality case]
\label{thm:design-fisher}
A spherical $(2e+1)$-design has at least $2M_e$ points.
A design attaining this bound is antipodal, and its inner products
between distinct points belong to
\[
 \{-1\}\cup\{t:C_e^{d/2}(t)=0\}.
\]
\end{theorem}
\begin{proof}
Fix $u\in D$ and consider the nonnegative polynomial on the sphere
\[
 F_u(x)=(1+\langle u,x\rangle)
                K_e(\langle u,x\rangle)^2.
\]
Its degree is $2e+1$. Its integral is $M_e$, by parity and the
reproducing identity, whereas its value at $u$ is $2M_e^2$.
The design identity gives $|D|\ge2M_e$. Equality forces
$(1+\alpha)K_e(\alpha)^2=0$ for every off-diagonal inner product
$\alpha$.

To prove antipodality, let $D'=D\cup(-D)$ and choose one point from
each antipodal pair of $D'$. The kernels at distinct chosen points
are nonzero and mutually orthogonal: changing a sign changes $K_e$
only by the factor $(-1)^e$. There are at most $M_e$ such kernels,
so $|D'|\le2M_e=|D|$. Hence $D'=D$.
\end{proof}

This is the equality statement in \cite{DGS}, Theorem~5.12.
The following proposition gives its converse.

\begin{proposition}[Evaluation-kernel criterion]
\label{prop:design-kernels}
Let $u_1$, $\ldots$, $u_{M_e}$ be points of $S^{d-1}$ representing
distinct antipodal pairs. Then $\{\pm u_i\}$ is a tight $(2e+1)$-design if and only if
\[
 C_e^{d/2}(\langle u_i,u_j\rangle)=0\quad(i\ne j).
\]
Equivalently, the functions
$K_e(\langle u_i,-\rangle)/\sqrt{M_e}$ form an orthonormal basis
of the restricted homogeneous polynomials of degree $e$.
\end{proposition}
\begin{proof}
Choose an orthonormal basis $f_1$, $\ldots$, $f_{M_e}$ of that polynomial
space, and form the square matrix
$E_{ij}=f_j(u_i)/\sqrt{M_e}$. The displayed kernel condition is
$EE^{\mathsf T}=I$, equivalent to $E^{\mathsf T}E=I$. The latter
says that the discrete average agrees with integration on every
product $f_if_j$. These products span the restrictions of homogeneous
polynomials of degree $2e$. Multiplication by powers of $\|x\|^2$
includes every lower even degree, and antipodality gives every odd
moment through degree $2e+1$. The reverse implication follows by
applying the design identity to the products $f_if_j$.
\end{proof}

\subsection{The three irrational cases}

The three remaining Chern-purity pairs violate the classical dimension
restrictions above. We give a direct proof that isolates the role of
irrational kernel zeros. For the two relevant degrees, these zeros are
\[
 \begin{array}{c|c}
 e&\text{zeros of }C_e^{d/2}\\ \hline
 2&\displaystyle\pm\frac1{\sqrt{d+2}}\\[4pt]
 3&\displaystyle0,\,\pm\sqrt{\frac3{d+4}}.
 \end{array}
\]
Their irrationality is incompatible with the second moment and
the rank of the required Gram matrix in the three cases below.

\begin{lemma}[An irrational-angle obstruction]
\label{lem:design-irrational}
Let $u_1$, $\ldots$, $u_m$ be points of $S^{d-1}$ satisfying
\[
 \sum_{i=1}^m u_i u_i^{\mathsf T}=\frac md I_d,
 \qquad m>d.
\]
Suppose that for some $q>0$ with $q^2\in\mathbb Q$ their
off-diagonal inner products belong to $\{0,\,\pm1/q\}$.
If $q\notin\mathbb Q$, then $m=2d$.
\end{lemma}
\begin{proof}
Write the Gram matrix as $G=I+S/q$, where $S$ is an integral
symmetric matrix. If $U$ has rows $u_i^{\mathsf T}$, the second
moment gives $U^{\mathsf T}U=(m/d)I_d$. Hence $G=UU^{\mathsf T}$
has eigenvalues $m/d$ and $0$, with multiplicities $d$ and $m-d$.
The eigenvalues of $S$ are therefore
\[
 \left(\frac md-1\right)q\quad(d\text{ times}),
 \qquad -q\quad(m-d\text{ times}).
\]
Since the characteristic polynomial of $S$ has integer
coefficients, the quadratic conjugate $q$ of $-q$ must also be an
eigenvalue. The only positive eigenvalue displayed above is
$(m/d-1)q$, so $m=2d$.
\end{proof}

For the icosahedron, $d=3$ and $m=6=2d$, so its irrational angles
are consistent with the lemma. In the three cases needed here, the
required number of antipodal pairs is larger than $2d$.

\begin{corollary}\label{cor:design-three-exclusions}
There is no tight $5$-design in $\mathbb R^5$ or $\mathbb R^8$,
and there is no tight $7$-design in $\mathbb R^5$.
\end{corollary}
\begin{proof}
Choose one vector from each antipodal pair of a hypothetical tight
$(2e+1)$-design. Theorem~\ref{thm:design-fisher} gives
$m=\binom{d+e-1}{e}$ representatives and the kernel zeros above.
Grouping the antipodal pairs in the second moment of the design
gives the identity in Lemma~\ref{lem:design-irrational}.
The three cases give
\[
 \begin{array}{c|r|c|r}
 (e,d)&m&q&2d\\ \hline
 (2,5)&15&\sqrt7&10\\
 (2,8)&36&\sqrt{10}&16\\
 (3,5)&35&\sqrt3&10.
 \end{array}
\]
In each row $q$ is irrational and $m\ne2d$, a contradiction.
\end{proof}

\subsection{The six lattice realizations}
\label{subsec:design-existence}

For $e=1$, the kernel is $K_1(t)=dt$. The criterion in
Proposition~\ref{prop:design-kernels} says that the antipodal
representatives form an orthonormal basis. Thus a tight $3$-design
is exactly a cross-polytope, settling $(n,b)=(1,22)$, including
uniqueness.

Let $E_8$ have minimum squared norm two, and let $\Lambda$ be the
Leech lattice with minimum squared norm four. For a positive definite
lattice $L$, write $L_s=\{x\in L:(x,x)=s\}$. The configurations
\[
 (E_8)_2/\sqrt2\subset S^7,
 \qquad \Lambda_4/2\subset S^{23}
\]
have $240$ and $196560$ points. Integrality and the minimum squared norms
give their non-antipodal angles
$\{0,\,\pm1/2\}$ and $\{0,\,\pm1/4,\,\pm1/2\}$, respectively.
These are exactly the roots of $C_3^4$ and $C_5^{12}$, and their
cardinalities are $2\binom{10}{3}$ and $2\binom{28}{5}$.
Proposition~\ref{prop:design-kernels} proves tightness.

Three further configurations arise from shell slices:
\begin{align}
 D_{7,5}&=\left\{\sqrt{\frac23}(x-v/2):
 x\in(E_8)_2,\ (x,v)=1\right\},&&v\in(E_8)_2,\label{eq:design-E7slice}\\
 D_{23,7}&=\left\{\frac{x-v/2}{\sqrt3}:
 x\in\Lambda_4,\ (x,v)=2\right\},&&v\in\Lambda_4,\label{eq:design-O23slice}\\
 D_{23,5}&=\left\{\sqrt{\frac25}(x-v/2):
 x\in\Lambda_4,\ (x,v)=3\right\},&&v\in\Lambda_6.\label{eq:design-276slice}
\end{align}
The involution $x\mapsto v-x$ proves antipodality. Their unnormalized
squared radii are $3/2$, $3$, $5/2$. The first slice gives the $56$ minimal
vectors of $E_7^*$.
The second gives the $4600$ minimal vectors of the odd unimodular
shorter Leech lattice. The third gives the $552$ vectors on the
$276$ equiangular lines.

The slice sizes follow from the shell moments.
For a spherical shell $D$ of squared radius $R$ that is a design
of strength at least $2j$, the moment identity is
\[
 \sum_{x\in D}(x,v)^{2j}
 =|D|\frac{(R(v,v))^j(2j-1)!!}
             {d(d+2)\cdots(d+2j-2)}.
\]
The preceding kernel argument gives strength seven for the $E_8$
shell and strength eleven for the Leech shell, so it supplies all
moments used here.
For an $E_8$ root $v$, the second moment gives $56$ at each of the
levels $\pm1$. For a Leech vector of squared norm four, the second
and fourth moments give $4600$ at each of the levels $\pm2$.
For a Leech vector of squared norm six, the moments through degree six give
\[
 N_0=75900,\qquad N_{\pm1}=48600,
 \qquad N_{\pm2}=11178,\qquad N_{\pm3}=552,
\]
where each signed level is counted separately. Higher levels are
excluded by the minimum squared norm.

For two distinct, non-antipodal points of the last slice, represented
by $x$ and $y$ in $\Lambda_4$, the inequalities
\[
 (x-y)^2\ge4,\qquad(v-x-y)^2\ge4
\]
force $(x,y)\in\{1,\,2\}$. After projection and normalization the
angles are therefore $\pm1/5$. The same calculation gives
$0$, $\pm1/3$ in \eqref{eq:design-O23slice} and $\pm1/3$ in
\eqref{eq:design-E7slice}. The kernel criterion proves tightness
in all three cases. The lattice constructions and their uniqueness
are treated in \cite{BannaiSloane,GoethalsSeidel,CKCorrection}.

\subsection{Characterization and uniqueness}
\label{subsec:design-uniqueness}

Two of the uniqueness statements follow from the classification of
simply laced root systems. Scale a tight $7$-design in dimension
eight to squared norm two. Its Gram matrix is integral, so its integral
span is an even lattice. The vectors of squared norm two form a
simply laced root system of rank eight, containing the $240$ design
vectors. The $ADE$ classification forces this root system to be
$E_8$, and the design is its full root system.

For a tight $5$-design in dimension seven, scale its vectors to squared
norm $3/2$, and call the resulting set $Y$. Adjoin $v\perp Y$ with
$v^2=2$. The vectors $v$ and $y+v/2$ ($y\in Y$) have squared norm two and
integral pairings, so generate an even rank-eight lattice. Its root
system has a root $v$ with at least $56$ roots at inner product one
with it. In the $ADE$ list of rank at most eight, only $E_8$ has this
property: the corresponding numbers in $E_6$, $E_7$, $E_8$ are $20$, $32$, $56$,
and those in $A_r$ and $D_r$ are $2(r-1)$ and $4(r-2)$. Thus the root system is
$E_8$. The $56$ vectors exhaust the slice at $v$, and transitivity
on $E_8$ roots proves uniqueness of its projection. These arguments
give the characterizations in \cite{BannaiSloane}, Theorems~7 and~11.

The remaining three uniqueness proofs use classical classification
results, which we describe briefly.
\begin{itemize}
\item For $(d,t)=(23,5)$, choose representatives of the $276$ antipodal
pairs. Their Gram matrix is $G=I+S/5$, where $S$ is an integral
Seidel matrix. The second moment gives $G^2=12G$, hence
\[
 (S-55I)(S+5I)=0.
\]
Goethals--Seidel classify the associated regular two-graph on
$276$ vertices \cite{GoethalsSeidel}. Their proof reduces to the
ternary Golay code. Uniqueness of its switching class determines
$G$ up to signs and permutation, and therefore determines the
antipodal design up to orthogonal transformation.

\item For $(d,t)=(24,11)$, scaling to squared norm four gives an even integral
lattice generated by the design. It has no roots: if $z$ had
$z^2=2$, all $(x,z)$ would be in $\{0,\,\pm1,\,\pm2\}$, whereas the
second and fourth design moments would give
\[
 \sum_x(x,z)^2=65520,\qquad
 \sum_x(x,z)^4=60480,
\]
contradicting $k^4\ge k^2$ for integers $k$.
The remaining lattice and binary-code argument is
\cite{BannaiSloane}, Theorem~15: the intersection numbers produce
a coordinate frame, and the resulting binary code is the extended
Golay code. The vectors are consequently the minimal vectors of
the Leech lattice.

\item For $(d,t)=(23,7)$, write $Y$ for the realization scaled to
squared norm three. Adjoin $v\perp Y$ with $v^2=4$ and lift by
$y\mapsto y+v/2$. The generated rank-$24$ lattice is even and contains
the lifted slice of squared norm four. The intersection numbers and a coordinate
frame reduce its determination to the Steiner system $S(3,6,22)$
and the associated binary code. Cohn--Kumar \cite{CKCorrection},
Section~3, Theorem~4, correct the argument in \cite{BannaiSloane},
Theorem~25: the lattice generated at this stage has index two in
the Leech lattice, whereas Bannai--Sloane identified it with the
Leech lattice itself. The correction preserves uniqueness of the
projected slice.
\end{itemize}
\begin{proof}[Proof of Theorem~\ref{thm:design-admissible}]
Corollary~\ref{cor:design-three-exclusions} excludes three of the
nine possible pairs. Section~\ref{subsec:design-existence} constructs
the designs for the other six pairs. The cross-polytope criterion,
the two root-system arguments, and the three classical uniqueness
results just described characterize all six up to orthogonal
transformation.
\end{proof}

\section{The common polynomial and the associated lattices}
\label{sec:comparison}

\subsection{The Gegenbauer polynomial}

With the normalization of the Riemann--Roch polynomial used above, put
\[
 \kappa_X(t)=\frac{\mathrm{RR}_X(4r(t-1))}{n+1}.
\]
For a manifold satisfying (P),
\begin{equation}\label{eq:cmp-common-kernel}
 \kappa_X(t)=\frac{C_n^{b/2}(t)}{C_n^{b/2}(1)},
 \qquad b=b_2(X).
\end{equation}
The numerator is also the reproducing kernel for restrictions of
homogeneous degree-$n$ polynomials to $S^{b-1}$, with respect to the
normalized surface measure. In particular,
\[
 C_n^{b/2}(1)=\binom{b+n-1}{n}.
\]
The known hyperk\"ahler examples in Table~\ref{tab:intro-pairs} satisfy (P). For the fourfolds, purity of $c_2$ suffices because $c_4$ is a top
class. For the sixfolds, Lemma~\ref{p:middle-Todd} gives (P) from purity of
$c_2$. For the two O'Grady types and the other cases, see \cite{BS}, Corollary~2.9, Examples~2.10--2.11 and
Propositions~4.1--4.2.

For the five designs of strength at least five in Table~\ref{tab:intro-pairs},
the respective normalized polynomials are
\[
 \frac{9t^2-1}{8},\qquad
 \frac{25t^2-1}{24},\qquad
 \frac{t(4t^2-1)}3,\qquad
 \frac{t(9t^2-1)}8,\qquad
 \frac{t(4t^2-1)(16t^2-1)}{45}.
\]
These designs are unique up to orthogonal transformation, by
Theorem~\ref{thm:design-admissible}.

To construct a tight design with this kernel, put
$M_n=\binom{b+n-1}{n}$. Proposition~\ref{prop:design-kernels}
reduces the problem to finding a positive semidefinite
$M_n\times M_n$ matrix of rank $b$, with diagonal entries one
and off-diagonal entries among the roots of $C_n^{b/2}$.
A Gram factorization gives $M_n$ unit vectors; adjoining their
negatives produces the design.

The number of antipodal pairs has a cohomological interpretation.
Whenever the corresponding tight design $D$ exists,
it is antipodal by Theorem~\ref{thm:design-fisher}, so that $|D|/2$
counts its antipodal pairs:
\begin{equation}\label{eq:cmp-middle-dimension}
 \frac{|D|}{2}=\binom{b+n-1}{n}
 =\dim_{\mathbb Q}\SH^{2n}(X,\mathbb Q).
\end{equation}
Indeed, Verbitsky's theorem identifies this middle-degree component
with $\Sym^nH^2(X,\mathbb Q)$; see
\cite{Beckmann}, Section~2.2, equation~(2.1).

\subsection{The Beauville--Bogomolov lattices and the design lattices}

Let $U$ be the even unimodular hyperbolic plane, and put
\[
 L_{\mathrm{K3}}=U^3\oplus E_8(-1)^2.
\]
We always use the primitive integral Beauville--Bogomolov form on
$H^2(X,\mathbb Z)$. The known lattices are listed in
Table~\ref{tab:cmp-bbf}; see \cite{Rapagnetta}, Introduction.
Every lattice in that table is even and has signature $(3,b-3)$.
For an even lattice $L$, write
\[
 A_L=L^*/L,\qquad q_L(\bar x)=(x,x)\pmod{2\mathbb Z}.
\]
In the table, $\langle a/d\rangle$ denotes the quadratic form on
$\mathbb Z/d\mathbb Z$ taking the value $a/d$ on a specified generator.

For the positive definite lattices, we fix the scales as follows.
Let $\Lambda$ be the Leech lattice of minimum squared norm
four, let $J$ be the odd unimodular shorter Leech lattice of minimum
squared norm three, and let $M$ be the span of the $552$ projected
vectors of squared norm $5/2$ defined below. The lattice in
Table~\ref{tab:cmp-design} is in each case the integer span of the
specified design vectors, rather than its saturation in an ambient lattice.

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l l r l@{}}
\toprule
Type&$H^2(X,\mathbb Z)$&$|\det|$&Discriminant form\\
\midrule
K3&$L_{\mathrm{K3}}$&1&$0$\\
$\mathrm{Kum}_2$&$U^3\oplus\langle-6\rangle$&6&$\langle-1/6\rangle$\\
$\mathrm{K3}^{[2]}$&$L_{\mathrm{K3}}\oplus\langle-2\rangle$&2&$\langle-1/2\rangle$\\
$\mathrm{OG}_6$&$U^3\oplus\langle-2\rangle^2$&4&$\langle-1/2\rangle^{\oplus2}$\\
$\mathrm{K3}^{[3]}$&$L_{\mathrm{K3}}\oplus\langle-4\rangle$&4&$\langle-1/4\rangle$\\
$\mathrm{OG}_{10}$&$L_{\mathrm{K3}}\oplus A_2(-1)$&3&$\langle-2/3\rangle$\\
\bottomrule
\end{tabular}
\caption{Primitive integral Beauville--Bogomolov lattices of the known
examples satisfying (P).}
\label{tab:cmp-bbf}
\end{table}

\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cc l c c l@{}}
\toprule
$b$&$t$&Span of the scaled design&Squared radius&$\det$&Integrality\\
\midrule
22&3&$\mathbb Z^{22}$&1&1&odd integral\\
7&5&$E_7^*$&$3/2$&$1/2$&nonintegral\\
23&5&$M$&$5/2$&$3/2$&nonintegral\\
8&7&$E_8$&2&1&even integral\\
23&7&$J$&3&1&odd unimodular\\
24&11&$\Lambda$&4&1&even unimodular\\
\bottomrule
\end{tabular}
\caption{Positive definite design spans at their natural lattice
scales. Scaling the vectors of $E_7^*$ and $M$ by $\sqrt2$ gives
odd integral lattices of minimum squared norm $3$ and $5$, with determinants
$2^6$ and $3\cdot2^{22}$, respectively.}
\label{tab:cmp-design}
\end{table}

The Beauville--Bogomolov and design lattices have different signatures, and the determinants and parities usually
differ as well. For instance, the O'Grady lattices have determinants
$4$ and $3$, whereas the corresponding positive definite lattices
$E_8$ and $\Lambda$ are unimodular.

\subsection{The two Leech hyperplane constructions}

The two rank-$23$ design lattices arise as follows. Let $v\in\Lambda$ have squared norm $m$, where $m=4$ or $6$,
and put
\[
 W_m=\Lambda\cap v^\perp.
\]
The vector $v$ is primitive: otherwise its division by an integer
at least two would contradict the minimum of $\Lambda$. Since
$\Lambda$ is unimodular,
\begin{equation}\label{eq:cmp-complement-discriminant}
 \det W_m=m,
 \qquad (A_{W_m},q_{W_m})
 \simeq\bigl(\mathbb Z/m\mathbb Z,
       q(\bar1)=-1/m\pmod{2\mathbb Z}\bigr).
\end{equation}
The sign in this formula comes from the anti-isometry between the
discriminant forms of primitive orthogonal complements in an even
unimodular lattice; see \cite{Nikulin}, Proposition~1.6.1.

For $m=4$, the vectors
\[
 x-v/2,\qquad x\in\Lambda,\quad x^2=4,\quad(x,v)=2,
\]
have squared norm three and span $J$. Indeed, $v$ and the $4600$
adjacent minimal vectors generate the
index-two sublattice
$\widetilde L=\{x\in\Lambda:(x,v)\in2\mathbb Z\}$;
see \cite{CKUniversal}, proof of Lemma~9.5, p.~140.
Its orthogonal projection to
$v^\perp$ is exactly the displayed span. The kernel is
$\mathbb Zv$, and therefore the determinant of the projected
lattice is $\det\widetilde L/v^2=4/4=1$.
The projected vectors have integral pairings and odd squared norms. This is the shorter Leech lattice; see also
\cite{MartinetModII}, Corollary~5.6. A combination has even squared
norm exactly when the sum of its coefficients is even. Such a combination
belongs to $\Lambda\cap v^\perp$.
Since the even sublattice of an odd unimodular lattice has index two,
both sides have determinant four. Hence
\begin{equation}\label{eq:cmp-shorter-even}
 J_{\mathrm{even}}=W_4.
\end{equation}

For $m=6$, the corresponding $552$ vectors are
\[
 x-v/2,\qquad x\in\Lambda,\quad x^2=4,\quad(x,v)=3.
\]
They have squared norm $5/2$ and non-antipodal inner products
$\pm1/2$. Their span is $M$, with
\begin{equation}\label{eq:cmp-552-span}
 M=W_6+\mathbb Z(x_0-v/2),\qquad [M:W_6]=2,
 \qquad\det M=\frac32,
\end{equation}
where $x_0$ is any vector in the slice. Thus $\sqrt2M$ is the odd
integral lattice of minimum squared norm five supporting the $276$ equiangular
lines; compare \cite{MartinetModII}, Section~5. The vectors of
integral squared norm in $M$ form precisely $W_6$: a vector in the
other coset has squared norm in $5/2+2\mathbb Z$.

To verify \eqref{eq:cmp-552-span}, take the standard extended binary Golay
code on $24$ coordinates and let $\mathcal O$ be its $253$ octads
containing coordinate $1$. With $\mathbf1=(1,\ldots,1)$, the vectors
\[
 v_k=4e_1+8e_k-\mathbf1\quad(2\le k\le24),\qquad
 w_O=4\sum_{i\in O}e_i-4e_1-\mathbf1\quad(O\in\mathcal O)
\]
lie in the hyperplane $5z_1+\sum_{i=2}^{24}z_i=0$ and have squared
norm $80$, with mutual inner products $\pm16$. These are vectors
from the indicated Leech slice: in the usual Golay-code coordinates,
put $u=(5,1,\ldots,1)$ and $v=u/\sqrt8$. For each displayed vector
$z$, the vector $x=(u+z)/\sqrt{32}$ is either of type
$(4,4,0^{22})/\sqrt8$ or of type $(2^8,0^{16})/\sqrt8$ with octad
support, so belongs to $\Lambda$, and
$x-v/2=z/(4\sqrt2)$. Thus their multiples by $1/4$ give one vector
on each of the $276$ lines at squared norm five.
The $23$ vectors $v_k/4$ have Gram matrix $4I_{23}+J_{23}$
and generate a sublattice of determinant $27\cdot4^{22}$.
Writing $c_O$ for the incidence vector of $O\setminus\{1\}$,
the coordinates of $w_O/4$ in this basis are
\[
 \frac12c_O-\frac16\mathbf1.
\]
Modulo the sublattice generated by the $v_k/4$, these coordinates
generate a group of order $3\cdot2^{11}$: their $3$-primary part
is the constant line, and their $2$-primary part is generated by
the complements of the $c_O$. These generate the shortened binary
Golay code, of dimension $11$. Consequently
\[
 \det(\sqrt2M)=\frac{27\cdot4^{22}}{(3\cdot2^{11})^2}
               =3\cdot2^{22},
 \qquad \det M=\frac32.
\]
The dimension-$11$ binary rank assertion is checked in
Appendix~\ref{app:golay-check} from the cyclic length-$23$ Golay
generator $x^{11}+x^9+x^7+x^6+x^5+x+1$, followed by the parity
extension.
The lattice $W_6+\mathbb Z(x_0-v/2)$ contains $M$, has index two
above $W_6$, and hence has the same determinant $3/2$. This proves
\eqref{eq:cmp-552-span}.

\subsection{Discriminant forms}

The Beauville--Bogomolov lattice of $\mathrm{K3}^{[3]}$ and
$J_{\mathrm{even}}$ are both primitive orthogonal complements of a vector
of squared norm four in an even unimodular lattice. On the design side,
\eqref{eq:cmp-shorter-even} gives
\[
 J_{\mathrm{even}}=v^\perp_\Lambda,\qquad v^2=4.
\]
On the hyperk\"ahler side, let $e$ and $f$ be a standard basis of $U$,
with $e^2=f^2=0$ and $(e,f)=1$. Then
\[
 (e+2f)^\perp_{L_{\mathrm{K3}}\oplus U}
 =L_{\mathrm{K3}}\oplus\mathbb Z(e-2f)
 \cong L_{\mathrm{K3}}\oplus\langle-4\rangle
 \cong H^2(\mathrm{K3}^{[3]},\mathbb Z).
\]
In each case, the anti-isometry for primitive orthogonal complements
in an even unimodular lattice gives the finite quadratic form
$\langle-1/4\rangle$. On the design side, this uses the identification
$J_{\mathrm{even}}=\Lambda\cap v^\perp$ obtained from the $4600$-point
configuration.

Moreover, the even indefinite lattice of signature $(3,20)$ with
this finite form is unique up to isometry, by
\cite{Nikulin}, Corollary~1.13.3: its rank is $23$, whereas its
discriminant group has length one. Thus
$H^2(\mathrm{K3}^{[3]},\mathbb Z)$ is, up to isometry, the unique
even lattice of signature $(3,20)$ with the discriminant form of
$J_{\mathrm{even}}$.

The two fourfold cases give further coincidences of discriminant
forms, with the rows interchanged. The dual $E_7$ of the
$\mathrm{Kum}_2$ design lattice $E_7^*$ has form
$\langle3/2\rangle=\langle-1/2\rangle$, the discriminant form of
the $\mathrm{K3}^{[2]}$ lattice. Likewise, the sublattice $W_6$
of vectors of integral squared norm in the $\mathrm{K3}^{[2]}$
design lattice $M$ has form $\langle-1/6\rangle$, that of the
$\mathrm{Kum}_2$ lattice. Each comparison is between lattices
of ranks $7$ and $23$.

\subsection{Open questions}

Do Chern-pure manifolds exist for any of the pairs $(2,5)$,
$(2,8)$, and $(3,5)$? For each of the six realized parameter
pairs, must every Chern-pure manifold have the integral
Beauville--Bogomolov lattice listed in Table~\ref{tab:cmp-bbf}?

We do not know a geometric explanation for the coincidence
of the six pairs realized by known Chern-pure manifolds with
the six design pairs.

\appendix

\section{Exact finite computations}\label{app:purity-sieve}

All programs in this appendix use exact integer or rational arithmetic
and the standard library of Python~3.10 or later. The first two blocks
are run consecutively; the Golay-code check is independent.

\subsection{The parameter sieve}

The following Python program implements the bounds
\eqref{p:initial-exponents}--\eqref{p:refined-exponents} and tests every
divisor of the final bound. It prints and checks the survivor table of
Lemma~\ref{p:finite-sieve}, the $3911$ higher-dimensional tests, and
the maximum list size $361$ at $n=14$. The analytic exclusion for $n\ge576$ is
Proposition~\ref{p:cutoff}.

\begingroup\footnotesize
\begin{verbatim}
from fractions import Fraction
from itertools import product
from math import factorial, isqrt, prod

def vp(z, p):
    e = 0
    while z % p == 0:
        z //= p
        e += 1
    return e

def vf(z, p):
    e = 0
    while z:
        z //= p
        e += z
    return e

def logp(z, p):
    e = 0
    while z >= p:
        z //= p
        e += 1
    return e

def primes(m):
    return [p for p in range(2, m + 1)
            if all(p % q for q in range(2, isqrt(p) + 1))]

def bounds(n):
    E = {}
    for p in primes(n + 1):
        h = vp(2, p) + logp(n - 1, p)
        R = (vf(n + 1, p) + n * vp(12, p)
             + 2 * (n - 1) * vp(2, p) + 2 * vf(n - 1, p))
        E[p] = max(h, R // (n - 2))
    while True:
        D = prod(p ** e for p, e in E.items())
        if D < 2 * n + 1:
            return None
        new = {}
        for p, e in E.items():
            A = (vf(n + 1, p) + n * vp(12, p)
                 + 2 * (n - 2) * vp(2, p) + 2 * vf(n - 2, p))
            new[p] = min(e, (A + 2 * logp(D - 2, p)) // (n - 2))
        if new == E:
            return E
        E = new

def row(n):
    E = bounds(n)
    if E is None:
        return [], 0
    choices = [[p ** j for j in range(e + 1)]
               for p, e in E.items()]
    result, tested = [], 0
    K = factorial(n + 1) * 12 ** n
    for factors in product(*choices):
        d = prod(factors)
        b = d - 2 * n + 2
        if b < 3:
            continue
        tested += 1
        I = Fraction(K * prod((d - 2 * k) ** 2 for k in range(1, n)),
                     d ** (n - 2) * prod(b + j for j in range(n)))
        if I.denominator == 1:
            result.append(b)
    return sorted(result), tested

expected = {
    3: [5, 8, 23], 4: [3], 5: [24], 7: [4], 21: [8],
    22: [6], 23: [4], 31: [4], 45: [8], 46: [6], 47: [4]
}
rows, counts = {}, {}
for n in range(3, 576):
    bs, count = row(n)
    if bs:
        rows[n] = bs
        print(n, bs)
    if n >= 6:
        counts[n] = count
assert rows == expected
total = sum(counts.values())
assert total == 3911
assert max(counts.items(), key=lambda item: item[1]) == (14, 361)
print("Higher-dimensional divisor candidates:", total)

\end{verbatim}
\endgroup

\subsection{The characteristic-class checks}

The following continuation computes the coefficients of $\log S$
independently from $S'=S(\log S)'$, verifies the four residues used
in Proposition~\ref{p:no-high-n}, and checks $F_4(3)=80/3$.
For the residue calculation, only $a=d/2$ and the first six coefficients
are needed, so we may set $n=6$ and $b=d-10$.

\begingroup\footnotesize
\begin{verbatim}
def characteristic_coefficients(n, b):
    a = Fraction(b, 2) + n - 1
    s, ell = [Fraction(1)], [Fraction(0)]
    for j in range(1, n + 1):
        s.append(s[-1] / (j * (a - j + 1)))
        ell.append(s[j] - sum(Fraction(k, j) * ell[k] * s[j-k]
                              for k in range(1, j)))
    t = [sum(s[k] * s[j-k] for k in range(j + 1))
         for j in range(n + 1)]
    return ell, t

for d, residue in [(16, 275), (48, 296), (64, 647), (96, 121)]:
    ell, _ = characteristic_coefficients(6, d - 10)
    g5 = 6 * ell[6]
    assert g5.numerator * pow(g5.denominator, -1, 691) % 691 == residue

ell, t = characteristic_coefficients(4, 3)
B = [Fraction(1, 6), Fraction(-1, 30),
     Fraction(1, 42), Fraction(-1, 30)]
F = 5 * (8 - sum(4 * j * ell[j] * t[4-j] / (B[j-1] * t[4])
                 for j in range(1, 5)))
assert F == Fraction(80, 3)
print("691 residues and F_4(3) verified")
\end{verbatim}
\endgroup

\subsection{The Golay-code rank calculation}\label{app:golay-check}

This check encodes coordinate $1$ by the lowest bit and the parity
coordinate by the highest bit. It row-reduces the complements of
the $c_O$ on the remaining $23$ coordinates. Their rank $11$,
together with the constant $3$-primary component, gives the index
$3\cdot2^{11}$ and the determinant in \eqref{eq:cmp-552-span}.

\begingroup\footnotesize
\begin{verbatim}
generator = sum(1 << j for j in (0, 1, 5, 6, 7, 9, 11))
code = []
for message in range(1 << 12):
    c = 0
    for j in range(12):
        if (message >> j) & 1: c ^= generator << j
    code.append(c | ((c.bit_count() % 2) << 23))
assert len(set(code)) == 4096
assert {c.bit_count() for c in code} == {0, 8, 12, 16, 24}
octads = [c for c in code if c & 1 and c.bit_count() == 8]
assert len(octads) == 253
basis = {}
for c in octads:
    v = (((1 << 24) - 1) ^ c) >> 1
    while v:
        j = v.bit_length() - 1
        if j not in basis:
            basis[j] = v
            break
        v ^= basis[j]
assert len(basis) == 11
assert 27 * 4**22 == (3 * 2**11)**2 * (3 * 2**22)
print("Golay octads, binary rank, and determinant verified")
\end{verbatim}
\endgroup


\end{document}